\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integral points on quadrics with one varying parameter},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Integral points on quadrics with one varying parameter}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\newcommand{\resultsrows}{%
For every computably enumerable \(W\) there is a computable
infinite totally real multiquadratic field \(L/\Q\) with
effective Northcott and decidable root set such that the
three sets of integer inputs in \eqref{eq:rows} soluble
over \(\mathcal O_L\) coincide. Their common set is many-one
equivalent to \(\mathcal C(W)\), with an injective reduction
from \(\mathcal C(W)\) using only positive primes.
The same answers hold over every unital ring
\(\mathcal O_L\subseteq R\subseteq\mathcal O_{L'}\) for
every finite extension \(L'/L\) of odd degree, and for
the binary test even over \(L'\).
When \(W\) is one-one complete, all three tests are
one-one complete even on prime inputs.}
\newcommand{\resultsmin}{%
Let \(L\) be any infinite totally real multiquadratic
extension of \(\Q\) with effective Northcott.
For each fixed \(f\in\Z[n,X_1,\ldots,X_r]\) of total
degree at most two with quadratic part of rank \(r\ge3\)
in the unknowns, the set of \(n\in\Z\) for which \(f=0\)
has a solution over \(\mathcal O_L\) is decidable.
Consequently over the ring in Theorem~\ref{th:rows}
for one-one complete \(W\), the minimum total degree
for undecidability with generically full quadratic
part in three or four unknowns is three.}

\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real algebraic field in
whose ring of integers two fixed families of quadrics in
three and four unknowns have undecidable solubility.
Only one integer parameter varies, and it enters linearly.
We control the primes represented by a binary norm through
splitting in successive quadratic extensions.
Two cross terms preserve each obstruction while making
the quadratic parts nondegenerate.
In these arities total degree three, including the parameter,
is minimal among families with generically nondegenerate
quadratic part over this ring.
\end{abstract}
\section*{AI Disclosure}
The author proposed the research question and provided
earlier manuscripts. OpenAI's Codex agents developed
the arguments, wrote the draft and checked finite examples.
The proofs have not undergone external peer review or
formal verification.
\tableofcontents
\clearpage

\section{Introduction}

Consider the following equations with integer input \(n\).
Each row adds one unknown.
\begin{equation}\label{eq:rows}
 \begin{array}{ll}
  Q_2(n) & x^2-2y^2=n,\\
  Q_3(n) & x^2-2y^2=n(1+xz),\\
  Q_4(n) & x^2-2y^2=n(1+xz+yw).
 \end{array}
\end{equation}
For \(n\ne0\) each equation defines a smooth geometrically
integral affine quadric. The last two have the rational
point \(x=1,\ y=0,\ z=1/n-1\), with \(w=0\) when present.
We ask whether the coordinates can be chosen integral in
a fixed algebraic extension.

Sun and Xie~\cite[Theorem 1.1]{SX} study four natural
number variables and five unrestricted integer variables.
Here we change the ring. We obtain no conclusion about
three or four unrestricted variables over \(\Z\).
Shlapentokh~\cite{Sh103} studied Diophantine questions
in infinite extensions of totally real fields.
Ganz~\cite[Theorem 5.2(3)]{Ganz103} obtains a computable
algebraic field with decidable root set and a complete
problem for systems of quadratics in three variables.
Proposition~5.13(2) there uses binary norms over a
transcendental extension. In \eqref{eq:rows} the binary
test works over an algebraic field with decidable root set
and over its ring of integers. The other rows ask an
integral question even though rational points are given.

\begin{definition}\label{def:conj}
For a computably enumerable set \(W\subseteq\mathbb N\)
let \(\mathcal C(W)\) be the problem of testing \(I\subseteq W\)
for finite \(I\), allowing an additional input
\(\bot\) which always has a negative answer.
A many-one reduction is a total computable map preserving
both answers. A problem is one-one complete if every
computably enumerable set admits an injective such reduction
to it and the problem itself is computably enumerable.
We say a field has effective Northcott if its elements
of absolute multiplicative height at most a given rational
bound can be listed effectively.
\end{definition}

\begin{restated}{th:rows}
\resultsrows
\end{restated}
\begin{restated}{th:min}
\resultsmin
\end{restated}

For instance at \(n=13\) we have
\(13^2-2(\sqrt{78})^2=13\).
If instead the field embeds in \(\Q_{13}\), reduction of
\(Q_4(13)\) at an integral solution forces both \(x,y\)
to vanish modulo \(13\), since \(2\) is a nonsquare there.
The two sides would then have valuations at least two
and exactly one. The same reasoning applies to \(Q_3(13)\).

\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=large]
 Q_2(n) \arrow[r,"z=0"] &Q_3(n)\arrow[r,"w=0"]& Q_4(n) \arrow[dl,swap,"\text{reduction}"]\\
 & \text{even valuations at excluded primes}
    \arrow[ul,swap,"\text{norms}"] &
\end{tikzcd}\)
\caption{Integral solutions pass to the right by adjoining
zeros. The local obstruction for the last equation recovers
the parity condition, which suffices for the first equation.}
\end{figure}

The construction below is a shorter alternative to the one
in the companion draft on quadratic degrees. It does not
require control of integral points on any auxiliary cubic.
We use the approximation results of Colliot-Th\'el\`ene and
Xu~\cite{CTX} only for the lower bound on total degree.

\section{A tower controlling one norm}

\begin{theorem}\label{th:rows}
\resultsrows
\end{theorem}

\begin{proof}
We use a computable algebraic closure of \(\Q\) and
construct finite totally real multiquadratic fields
starting at \(F=\Q\). At each stage \(s\ge1\) assign a new
odd prime \(P_s>\max(11,s)\) to the next input \(I_s\) of
\(\mathcal C(W)\) in a computable enumeration without
repetitions. Choose the primes strictly increasing.
The prime \(P_s\) must split completely in \(F\) and
be inert in \(\Q(\sqrt2)\).
Every actual quadratic step below introduces ramification
at a fresh odd prime. Thus if the preceding field did not
contain \(\sqrt2\), the next one cannot contain it either.
Indeed adjoining \(\sqrt2\) would be unramified at that
prime. Chebotarev~\cite{Cheb51} applied to \(F(\sqrt2)/\Q\) therefore
gives the required primes, and all tests are effective.

Call an assigned prime pending until its input is seen
to be affirmative. At each stage inspect the first \(s\)
steps of the enumeration of \(W\). Activate every pending
prime whose finite set has now appeared, in increasing
order. Never activate the input \(\bot\). If \(s\) is
an odd prime not assigned to any input, also perform
the following step for \(p=s\). It cannot be assigned
in the future by the stage bound. Thus each odd prime is
eventually processed exactly once unless it remains
pending forever.

For a prime \(p\) to be processed remove it from the
pending list if necessary. Seek an odd \(a>\sqrt p\) and set
\[
                    A=(a^2-p)/2.
\]
For every still pending \(l\), require \(A\) to be a
nonzero square modulo \(l\). Indeed \(x^2-2y^2=p\)
has \(l+1\) solutions in \(\F_l\) by the norm map from
\(\F_{l^2}\), and at most two have \(y=0\).
At a newly activated \(p\) we can also impose \(a=0\bmod p\).
Choose a fresh odd prime \(q\) distinct from all the
foregoing primes, unramified in \(F\), split in
\(\Q(\sqrt p)\), and so large that
\(q^{1/8}/\sqrt2>2^s\). At \(q\) take a root of \(a^2=p\)
modulo \(q\) and one of the lifts modulo \(q^2\)
which is not a root. The Chinese remainder theorem gives
\(a\) satisfying all these conditions.
Adjoin the positive square root of \(A\). Since \(q\Vert A\)
this is a quadratic extension ramified at \(q\), and
all pending primes stay split by Hensel's lemma.
The pair \((a,\sqrt A)\) is integral and represents \(p\).
The prime two itself is \(2^2-2\).

Let \(L\) be the union. Infinitely many stages adjoin
roots since infinitely many odd primes split in
\(\Q(\sqrt2)\) and cannot be assigned. Write \(H\) for
absolute multiplicative height. For a new element \(\alpha\)
of a single step let \(\alpha'\) be its relative conjugate.
The nonzero element \(t=(\alpha-\alpha')^2\in F\) is \(A\)
times a square in \(F\). At every place over \(q\) its
valuation is odd, so the product formula gives
\[
         q\le H(t)^2\le 16H(\alpha)^8 .
\]
Indeed the normalised sum of absolute local logarithms is
\(2\log H(t)\), and the terms above \(q\) contribute at
least \(\log q\). Thus \(H(\alpha)>2^s\). For any height
bound it suffices to search a computable finite layer.
There one can enumerate primitive minimal polynomials by
the degree bound \(d\) and coefficient bound
\(2^d\max(1,H)^d\) for height at most \(H\), factor them
and test the heights of the roots. This proves effective
Northcott. To decide membership of an algebraic number
use an upper bound for its height and compare against the
finite list. Factoring a univariate polynomial now gives
the root test.

Let \(\mathcal B\) consist of the primes pending forever.
For integer \(n\ne0\) we claim that all three tests amount to
\begin{equation}\label{eq:par}
                  v_P(n)\equiv0\pmod2\qquad(P\in\mathcal B).
\end{equation}
If this holds, multiply the representations of primes
outside \(\mathcal B\), squares and \(-1=1^2-2\cdot1^2\)
using
\[
 (x^2-2y^2)(a^2-2b^2)=(xa+2yb)^2-2(xb+ya)^2 .
\]
The pair so obtained lies in \(\mathcal O_L^2\). Set the
extra coordinates to zero.

Conversely take \(P\in\mathcal B\) with \(v_P(n)\) odd.
There is an embedding \(L\hookrightarrow\Q_P\), by complete
splitting at assignment and every subsequent step.
The finite \'etale algebra \(L'\otimes_L\Q_P\) has odd
dimension, so one field factor has odd degree. Its
ramification index \(e\) and residue degree are odd.
In its residue field \(2\) is still a nonsquare. For
the normalised discrete valuation \(v\) on this factor
and \(x,y\) not both zero,
\[
           v(x^2-2y^2)=2\min\{v(x),v(y)\},
           \qquad v(n)=e\,v_P(n).
\]
This excludes \(Q_2(n)\) even without integrality.
For \(Q_4(n)\), the images of integral coordinates belong
to the valuation ring. Reduction modulo its maximal ideal
forces \(x,y\) to vanish there. Hence \(1+xz+yw\) is a
unit and the displayed parity again gives a contradiction.
This also rules out \(Q_3(n)\), which would give a point
by taking \(w=0\). These proofs use no membership algorithm
for \(R\).

Zero has the zero solution. For other inputs factor
\(|n|\) and retain the primes of odd exponent. An assigned
prime can be recognised by simulating through its stage
bound. Take the union of the finite inputs attached to
the retained assigned primes, with \(\bot\) absorbing.
An empty union, also used at zero, is affirmative.
This gives the upper reduction. The lower reduction sends
\(I_s\) to \(P_s\). The answer is affirmative precisely when
\(P_s\) is activated. One-one completeness follows by
using singleton inputs.

Finally for \(n\ne0\), the two matrices of the quadratic
parts in the last two rows have determinants \(n^2/2\)
and \(n^4/16\), respectively. The first row has determinant
\(-2\). The target \(n\) is nonzero, so the gradient
cannot vanish on the affine quadric. Homogenisation adds
one to the rank, giving geometric integrality.
\end{proof}

\begin{example}\label{ex:note}
Start the enumeration with \(\bot,\varnothing\) and take
\(P_1=13,\ P_2=37\). Both are inert in \(\Q(\sqrt2)\).
The field is still \(\Q\) at the start of the second stage.
For activation of \(37\) the choices
\[
       q=1048583,\quad a=909571,\quad A=413659702002
\]
satisfy \(a^2-2A=37\), \(q\Vert A\), \(37\Vert A\)
and \(A\equiv1\bmod13\). Also \(q>2^{20}\), as needed
for the height condition at stage two. The new point
\((a,\sqrt A,0,0)\) solves \(Q_4(37)\), and \(13\) stays
split. The script \path{check_one_parameter.py} verifies
these identities and the obstruction modulo \(13^2\).
\end{example}
\section{Why the cross terms need degree three}

\begin{theorem}\label{th:min}
\resultsmin
\end{theorem}

\begin{proof}
The upper bound on total degree forces the quadratic
part \(q\) in the unknowns to be independent of \(n\).
Complete the square with a fixed common denominator.
Thus the condition is
\[
          q(Y)=c(n),\qquad Y\in t(n)+d\mathcal O_L^r ,
\]
where \(d>0\) is fixed, \(t\) has integral affine entries
and \(c\) is integral polynomial. If \(q\) is definite,
all conjugates of every coordinate are bounded effectively
in terms of \(|c(n)|\) and the smallest absolute eigenvalue
of its matrix. Effective Northcott lists the candidates.
The coset test amounts to integrality of
\((Y-t(n))/d\), decidable for algebraic numbers.

Assume \(q\) indefinite. Put in \(S\) the primes dividing
\(2d\) or the determinant of twice the symmetric matrix
of \(q\). For each \(p\in S\) the local compositum is
contained in the field obtained from \(\Q_p\) by adjoining
all square roots of rational \(p\)-adic numbers. This is
finite by finiteness of local square classes. A single
finite layer \(J\subset L\) therefore realises all these
completions, at every place over \(S\) by normality.
It depends only on the fixed family and field. The
decision algorithm may hard-code \(J\). No uniform
computation of the stabilisation stage is asserted.

Outside \(S\) the lattice is unrestricted locally and
the reduction contains a hyperbolic plane, so every
integral target is represented smoothly and lifts.
At \(S\) test the given compact open coset over \(J\)
at every place above these primes. For \(c(n)\ne0\)
every solution is smooth. Search for a Hensel certificate
and in parallel for failure modulo a prime power, which
terminates in the insoluble case by compactness. The
real tests are automatic by indefiniteness.

If \(c(n)=0\), first test the zero vector globally.
Otherwise require a nonzero local zero everywhere. When
the coset contains zero this is ordinary isotropy, tested
by primitive vectors and then scaling. In the other cosets
all solutions are smooth. The Hasse--Minkowski theorem
gives a nonzero zero over \(J\). Weak approximation on
the resulting rational projective quadric, together with
approximation of the scalars, gives a vector over \(J\)
in the required neighbourhoods above \(S\). Multiply by
a rational integer sufficiently close to one at \(S\)
and divisible by high powers of all remaining denominator
primes. This gives the required integral vector.

Suppose \(c(n)\ne0\). Choose a real place for strong
approximation. For \(r\ge4\), Theorem~6.1 of
Colliot-Th\'el\`ene and Xu~\cite{CTX} applied to the
unary form \(\langle c(n)\rangle\) gives an integral
representation approximating the local vectors at \(S\).
For \(r=3\) first choose a quadratic layer \(J'/J\)
inside \(L\), possible by infinitude. Copy each local
point over \(J\) to all places of \(J'\) above it.
To apply Theorem~6.3 of~\cite{CTX}, fix a rational point
over \(J\) by Hasse--Minkowski. With that base point,
the obstruction is the sum of local invariants of
quaternion classes \((-\det(q)c(n),a_v)\), where the
norm classes of the local points are obtained from the
same torsor under extension. Restriction multiplies
each invariant by the corresponding local degree.
Above each old place these degrees sum to two, so the
new sum vanishes. If the discriminant class becomes
trivial there is no condition. The form is still isotropic
at a real place, and integral approximation gives the
required vector over \(J'\). Conversely any integral
solution over \(L\) passes the fixed local tests, by
the choice of \(J\). This proves decidability.
The two families in \eqref{eq:rows} of arities three and
four attain total degree three.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}